\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two bilateral shifts separate every finite order of transitivity},
 pdfauthor={David LaPierre},pdfsubject={Operator algebras},
 pdfkeywords={transitive algebra, bilateral shift, invariant subspace, strong density}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Two bilateral shifts and finite transitivity\hfil
 \normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\R}{\mathcal R}
\newcommand{\PP}{\mathcal P}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\wot}{\mathrm{WOT}}
\newcommand{\bn}[1]{\lVert #1\rVert}
\newcommand{\bt}[1]{\lVert #1\rVert_{\infty\to 2}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\alg}{alg}
\title{\vspace{-1.6em}Two bilateral shifts separate every finite\\order of transitivity}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a bilateral shift $S$ of multiplicity one. For each integer
$n\ge1$ we construct a bilateral shift $T$ of countably infinite
multiplicity such that the unital algebra generated by $S,T$ is
$n$-transitive, yet its weak operator closure fails to be
$(n+1)$-transitive. The distance of $S^*$ from this closure is one.
This disproves Conjecture~14 of Abramovich, Aliprantis, Sirotkin
and Troitsky at every proposed order and proves Conjecture~0.2
of H.~P. Rosenthal. The construction uses an invariant vector
Hardy space at order $n+1$ and a determinant on finite rotation
orbits to exclude obstructions at lower orders. Theorem~1,
Corollary~2 and Proposition~3 have been formalized in Lean.
\end{abstract}

\section{Simultaneous approximation}

Let $\HH$ be a complex Hilbert space. A unital algebra
$\mathcal B\subseteq B(\HH)$ is \emph{$n$-transitive} if for every
linearly independent $x_1,\ldots,x_n\in\HH$ the set
\[
             \{(Ax_1,\ldots,Ax_n): A\in\mathcal B\}
\]
is norm dense in $\HH^n$. We use the Hilbert sum norm. Any
equivalent finite product norm gives the same density condition.
We write $\alg(S,T)$ for the unital
algebra generated by $S,T$, using only nonnegative powers.
Write WOT for the weak operator topology. A bilateral shift of
multiplicity $d$ has an orthonormal basis $(e_{k,j})_{k\in\Z,\,j\in J}$
on which it sends $e_{k,j}$ to $e_{k+1,j}$, with $|J|=d$.

\begin{theorem}\label{thm:main}
Let $S$ be any bilateral shift of multiplicity one on $\HH$.
For every $n\ge1$ there is a bilateral shift $T$ of countably
infinite multiplicity on $\HH$ such that $\alg(S,T)$ is
$n$-transitive and $\A=\overline{\alg(S,T)}^{\,\wot}$ fails to be
$(n+1)$-transitive. There are linearly independent $x_1,\ldots,x_{n+1}$
with $\sum_i\bn{x_i}^2=1$ such that
\[
  \min_{A\in\A}\sum_{i=1}^{n+1}\bn{Ax_i-S^*x_i}^2=1,
             \qquad \dist(S^*,\A)=1
\]
where the second distance is in operator norm.
\end{theorem}

\begin{corollary}[H.~P. Rosenthal's Conjecture~0.2]\label{cor:ros}
Every bilateral shift of multiplicity one belongs to a proper
strongly closed unital algebra with no nontrivial closed invariant
subspaces.
\end{corollary}
\begin{proof}
Take $n=1$. Separate WOT continuity of multiplication makes $\A$
an algebra. It is strongly closed and omits $S^*$. Every nonzero
vector has dense orbit, so a closed invariant subspace containing
one is the whole space.
\end{proof}

\subsection{Consequences and related work}

For $n=2$ we can approximate any assignment on two independent
inputs. On a particular triple the zero operator is a best approximation
to the backward shift. As we prove below, adjoining $S^*$
restores strong density.

Abramovich, Aliprantis, Sirotkin and Troitsky \cite[Conjecture~14]{AAST}
asked whether $n$-transitivity implies $(n+1)$-transitivity for $n>1$.
Theorem~\ref{thm:main} gives a counterexample for each such $n$ on a
separable complex Hilbert space. Their notion is approximate
interpolation. Exact interpolation is a different condition.

Fang, Hadwin and Ravichandran \cite[Introduction]{FHR} attribute to
Arveson the question whether two-fold transitivity implies strong
density in $B(\HH)$. The case $n=2$ gives a negative answer. Their
positive theorem assumes in addition that the algebra contains the
commutant of a finite von Neumann algebra. The question of Radjavi
and Rosenthal recorded just before \cite[Corollary~3.8]{FHR} asks
whether normal generators suffice for strong density of a transitive
algebra. Our two generators are normal and the weak operator closure
is proper.

A transitive algebra containing the unilateral shift of multiplicity
one is strongly dense \cite{Arv,NRR}. For the bilateral shift, Hadwin,
Nordgren, Radjabalipour, Radjavi and Rosenthal \cite[p.~582]{HNRRR}
asked the corresponding question. H.~P. Rosenthal
\cite[Conjecture~0.2]{Ros} conjectured the existence of a proper
strongly closed transitive example. Corollary~\ref{cor:ros} proves
this. We impose no weighted-shift model on $T$ in the basis of $S$.

Douglas and Xu \cite[p.~1]{DX} call an operator \emph{catalytic} if
every transitive algebra containing it is strongly dense. Their
introduction attributes this property to every nonscalar normal
operator of multiplicity one. The distinction is between containing
$S$ and containing the von Neumann algebra $W^*(S)$. Arveson's
density theorem \cite[Theorem~3.3]{Arv} requires a countably
decomposable maximal abelian self-adjoint subalgebra. On our
separable space $W^*(S)$ qualifies, but Theorem~\ref{thm:main}
gives $S\in\A$ and $\dist(S^*,\A)=1$. Thus the example contradicts
the introductory assertion about individual operators. Arveson's
theorem and the results of \cite{DX} on bundle shifts are unaffected.

Higher transitivity for linear spaces of operators is studied in
\cite{DMR}. In the algebra problem the obstruction must survive
arbitrary products. Recent examples for ordinary transitivity include
the transitive commutant in \cite{OAI} and the single-operator
constructions in \cite{Anth,Badea,BCNR}. The indicated commutant and
the algebras of polynomials in a single operator cannot give two-fold
transitivity. Indeed, if every member commutes with a nonscalar operator
$B$, choose $x$ with $x,Bx$ independent. Their joint orbit is
contained in the closed graph of $B$. This observation applies also
to the weak operator closure.

\subsection{A common obstruction}

\begin{proposition}\label{prop:words}
For each prescribed $S$ and each $n\ge1$, one can choose $T$ and
the normalized independent tuple $x$ in Theorem~\ref{thm:main} so
that for every nonempty forward word $U$ in $S,T$ and every $A\in\A$,
\begin{equation}\label{eq:witness}
  \sum_{i=1}^{n+1}\bn{Ax_i-U^*x_i}^2
       =1+\sum_{i=1}^{n+1}\bn{Ax_i}^2,\qquad \dist(U^*,\A)=1.
\end{equation}
For this same $T$, every unital algebra containing $S,T,S^*$ is
strongly dense in $B(\HH)$.
\end{proposition}

\clearpage
\section{Weighted rotations and a Hardy space}\label{sec:frame}

Set $r=n+1$. Identify $\HH$ with $L^2(\T,m)$ by taking a bilateral
basis for $S$ to the Fourier basis, so $S=M_z$. Here $m$ is
normalized Haar measure on the unit circle, and $M_b$ denotes
multiplication by $b$. Write $A^{(\ell)}$ for the diagonal action
on $\HH^\ell=L^2(\T,\C^\ell)$ and $H^2_\ell$ for the subspace with
no negative Fourier coefficients. Put $H^2=H^2_1$. Boundary
identities hold almost everywhere.

The construction has two aims. At level $r$ we build an invariant
space in which every forward letter increases the lowest possible
Fourier degree. The first degree then gives the obstruction
\eqref{eq:witness}. At every lower level we must rule out
\emph{all} obstructions. We encode weighted rotations in $T$ so
that a determinant on each rotation orbit detects the dimension of
a possible wandering space. The same scalar phase that disappears
in the $r$-dimensional construction will survive in every smaller
dimension.

\subsection{A phase with two limiting values}

Measure angles in turns. Set $\xi=e^{2\pi i/r}$ and
$\psi(e^{2\pi i x})=\xi^{\lfloor rx\rfloor}$. Starting with
$D_0=1$, put
\[
 b_k=D_{k-1},\qquad q_k=2r b_k+1,\qquad D_k=b_k q_k,\qquad
 \omega_k=e^{2\pi i/q_k},\qquad g_k z=\omega_k z\quad(k\ge1).
\]
The $q_k$ are pairwise coprime, since every earlier $q_i$ divides
$b_k$. In particular $q_k\ge5$. Define
\begin{equation}\label{eq:phase}
  \psi_k(z)=\psi(z^{b_k}),\qquad \Psi_k=\prod_{i=1}^k\psi_i,\qquad
  c_k(z)=\overline{\Psi_k(z)}\,\Psi_k(\omega_k z).
\end{equation}

\begin{lemma}\label{lem:phase}
For $1\le s<r$,
\[
  \lim_{k\to\infty}\int_{\T} c_k^s\,dm=\frac{1+\xi^s}{2},
        \qquad \liminf_{k\to\infty}\inf_{\lambda\in\T}
                   \bn{c_k^s-\lambda}_2>0 .
\]
\end{lemma}
\begin{proof}
The last ratio $\overline{\psi_k(z)}\psi_k(\omega_k z)$ is $\xi$
when translation by $b_k/q_k$ crosses one of the $r$ jumps of
$\psi$ in the variable $z^{b_k}$. It is $1$ otherwise. The crossing
arcs are disjoint and their total measure $r b_k/q_k$ tends to $1/2$.
The earlier ratios differ from $1$ only on a set of measure at most
$r\sum_{i<k}b_i/q_k=o(1)$, since $b_{i+1}/b_i=q_i\to\infty$.
This proves the limit, whose modulus is strictly less than one
and is zero for $r=2$. For $|f|=1$ the squared distance to the
unimodular constants is $2-2|\int f\,dm|$.
\end{proof}

\subsection{An invariant space at the first failed order}

Choose unitary Laurent polynomial matrices $A_k$ of size $r$ with
$\bn{A_k-\psi I_r}_{L^2(\mathrm{HS})}\le 2^{-k}$, using the
Hilbert--Schmidt norm. Here is a construction. If $a$ is a
Fej\'er mean of $\psi$, then $|a|\le1$ and the means converge to
$\psi$ in $L^2$. By scalar Fej\'er--Riesz factorization choose an
analytic polynomial $b$ with $|b|^2=1-|a|^2$. Equivalently, pair
the off-circle roots of the nonnegative Laurent polynomial with
their reciprocal conjugates and take half the multiplicity of each
circle root. Then $\bn b_2\to0$ and
\[
 \begin{pmatrix}a&-\overline b\\ b&\overline a\end{pmatrix}
 \ \longrightarrow\ \operatorname{diag}(\psi,\overline\psi)
 \quad\text{in }L^2 .
\]
Multiply these two-coordinate unitaries in the planes $(i,r)$,
$1\le i<r$. The target product is $\psi I_r$ because
$\overline\psi^{\,r-1}=\psi$. The errors add by telescoping.

Set $B_j(z)=A_j(z^{b_j})$, $P_k=B_k\cdots B_1$ and
$\Theta=\lim_k\overline{\Psi_k}P_k$. Successive differences are
summable in $L^2$ and hence absolutely summable almost everywhere.
The limit is unitary. For $j>k$ the factor
$\overline{\psi_j}B_j$ is invariant under $g_k$, since $q_k\mid b_j$.
All these factors occur on the left, so they cancel in
\begin{equation}\label{eq:cancel}
       c_k(z)\Theta(z)^*\Theta(\omega_kz)=P_k(z)^*P_k(\omega_kz).
\end{equation}
Choose a positive integer $m_k$ so large that the Laurent matrix
$F_k(z)=z^{m_k}P_k(z)^*P_k(\omega_k z)$ has only strictly positive
powers. Define
\[
 (U_k f)(z)=z^{m_k}c_k(z) f(\omega_k z),\qquad
 \D_l=\Theta z^l H^2_r\quad(l\in\Z).
\]
Each $U_k$ is unitary. In the coordinates of $\Theta$ its $r$-fold
action is $v(z)\mapsto F_k(z)v(\omega_kz)$ by \eqref{eq:cancel}.
Consequently
\begin{equation}\label{eq:levels}
 S^{(r)}\D_l=\D_{l+1},\qquad U_k^{(r)}\D_l\subseteq\D_{l+1},\qquad
 U_k^{q_k}=M_{\gamma_k},\quad
 \gamma_k(z)=\beta_k z^{m_k q_k},\quad \beta_k\in\T .
\end{equation}
The last identity follows by telescoping the $c_k$ factors around
the orbit. The spaces $\D_l$ decrease to zero as $l\to+\infty$ and
their union is dense.

\section{Recovering the rotations from two generators}\label{sec:recover}

We need an approximation accurate enough to distinguish a monomial
from a function whose phase varies. We first choose the accuracy at
each stage, then construct a single unitary realizing all the tests.

\subsection{A finite-orbit estimate}

For a scalar function $f$ write $f_-$ for the projection onto
strictly negative frequencies and $f_+=f-f_-$. We first prove that
for $|f|,|h|\le1$,
\begin{equation}\label{eq:product}
  \bn{(fh)_-}_2\le \frac{1+\sqrt 2}{2}\bigl(\bn{f_-}_2+\bn{h_-}_2\bigr).
\end{equation}
For trigonometric polynomials pair
$fh=f_+h_++f_-h+fh_--f_-h_-$ with $(fh)_-$. The first term drops
out. The last pairing equals $\langle f_-h_-,fh\rangle$ since
$f_-h_-$ has only negative frequencies. Writing $u=\bn{f_-}_2$,
$v=\bn{h_-}_2$ and $x=\bn{(fh)_-}_2$, Cauchy--Schwarz gives
$x^2\le(u+v)x+uv$, which implies \eqref{eq:product}.
Contractive Fej\'er means approximate both functions and their
products in $L^2$, proving the estimate in general.

By expanding a determinant and iterating \eqref{eq:product}, we obtain
a constant $C_a$ for each $a$ such that for an $a$ by $a$ matrix $G$
with entries bounded by one,
\begin{equation}\label{eq:minor}
    \bn{(\det G)_-}_2\le C_a\max_{i,j}\bn{(G_{ij})_-}_2 .
\end{equation}

\begin{lemma}\label{lem:stable}
Fix a rotation $g$ of order $q\ge2$, a positive integer $d$ and
$\rho>0$. There is $\eta>0$ such that whenever $|f|=1$,
$\bn{f_-}_2\le\eta$ and
\[
      \prod_{v=0}^{q-1} f(g^v z)=\beta z^{dq},
                \qquad |\beta|=1,
\]
we have $\inf_{\lambda\in\T}\bn{f-\lambda z^d}_2<\rho$.
\end{lemma}
\begin{proof}
Otherwise take a sequence $f_i$ with negative parts tending to
zero for which the conclusion fails. By \eqref{eq:product} the
product of the other $q-1$ rotated factors has negative part tending
to zero as well. This product equals $\beta_i z^{dq}\overline{f_i}$.
Hence the Fourier tails of $f_i$ below zero and above $dq$ both
tend to zero in $L^2$.

Projection to frequencies $0,\ldots,dq$ gives a subsequence
converging in $L^2$ to a polynomial $f$. Pass to a further
subsequence on which the phases converge and the functions converge
almost everywhere at all $q$ rotated arguments. Thus $f$ is
unimodular and its rotated product is a phase times $z^{dq}$
as a polynomial identity. It has no nonzero root and its order
at zero is $d$. This contradicts the failure of the conclusion.
\end{proof}

For every $k$ choose $0<\eps_k\le2^{-k}$ so that
Lemma~\ref{lem:stable} applies with tolerance $C_s\eps_k$ in
each of the following $r-1$ tests, using $C_s$ from \eqref{eq:minor}.
\begin{equation}\label{eq:tests}
 g=g_k,\quad q=q_k,\quad d=s(D_k+m_k),\quad
 \rho=2^{-k},\qquad 1\le s<r .
\end{equation}
All these data are fixed. We need no uniformity in $q$ or $d$.

\subsection{One unitary encoding the rotations}

For $B\in B(\HH)$ define a norm using bounded inputs in all
finite vector dimensions by
\[
 \bt B=\sup_{\ell\ge1}\ \sup_{\|f\|_{L^\infty(\C^\ell)}\le1}
                 \bn{B^{(\ell)}f}_2 .
\]
Here the pointwise vector norm is Euclidean. This quantity is at most
$\bn B$, and multiplication by a unimodular scalar function on either
side preserves it. For a multiplier times a rotation it is the
$L^2$ norm of the multiplier. In particular a single bound applies to every
finite amplification.

\begin{lemma}\label{lem:extract}
There are numbers $0<t_i<1$ such that the ordered products
$W_k=\phi_{t_1}(U_1)\cdots\phi_{t_k}(U_k)$, where
$\phi_t(w)=(t-w)/(1-tw)$, converge strongly to a unitary $W$
satisfying $W^{(r)}\D_l\subseteq\D_l$ for all $l$. Put $T=SW$.
For $1\le j\le k$ the norm closure of $\alg(S,T)$ contains $V_{k,j}$
with
\begin{equation}\label{eq:extract}
              \bt{V_{k,j}-S^{D_k}U_j}\le\eps_k .
\end{equation}
\end{lemma}
\begin{proof}
Since $|\phi_t|=1$ on $\T$, the operator $\phi_t(U_j)$ is
unitary. Its Neumann series places it in the norm-closed unital
algebra of $U_j$. For $U=U_j$, $q=q_j$ and $\gamma=\gamma_j$, grouping that
series modulo $q$ using \eqref{eq:levels} gives
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 \phi_t(U)&=\sum_{v=0}^{q-1}M_{\alpha_v}U^v,\\
 \alpha_0&=\frac{t(1-t^{q-2}\gamma)}{1-t^q\gamma},
 &\alpha_v&=-\frac{(1-t^2)t^{v-1}}{1-t^q\gamma}
                         \quad(1\le v<q).
 \end{aligned}
\end{equation}
For $j$ fixed these coefficients are uniformly bounded as $t\uparrow1$,
since $|1-t^q\gamma|\ge1-t^q$ and
$\alpha_0=t-(1-t^2)t^{q-1}\gamma/(1-t^q\gamma)$. Except at the
finite set where $\gamma=1$, they tend to $1$ for $v=0$ and to
zero otherwise. Each $U^v$ is a unimodular multiplier times a
rotation. The same is true of its adjoint, so dominated convergence
and the finite sum give
\begin{equation}\label{eq:small}
   \bt{\phi_t(U)-I}+\bt{\phi_t(U)^*-I}\longrightarrow0 .
\end{equation}

Let $W_0=I$ and $W_i=W_{i-1}\phi_{t_i}(U_i)$. Once the preceding
factors are fixed, make
\[
   \Delta_i=\bt{W_i-W_{i-1}}+\bt{W_i^*-W_{i-1}^*}
\]
arbitrarily small by choosing $t_i$ close to one. For the forward
difference use unitarity of the prefix. For the adjoint difference
$\big(\phi_{t_i}(U_i)^*-I\big)W_{i-1}^*$, the prefix adjoint is
bounded on vector-valued $L^\infty$ uniformly in the vector dimension
by its finite expansion \eqref{eq:coeff}. 
We determine how small $\Delta_i$ must be by a finite calculation
with the first $k$ factors.

Each term of $W_k$ in \eqref{eq:coeff} is a multiplier followed by
rotation through $\prod_{i\le k}\omega_i^{v_i}$, $0\le v_i<q_i$.
These rotations exhaust the $D_k$-th roots of unity without
repetition by pairwise coprimality. Write $\alpha_{i,v}$ for the
coefficients of factor $i$. The term with rotation $\omega_j$ is
$M_{\lambda_{k,j}}U_j$, where
\begin{equation}\label{eq:lambda}
 \lambda_{k,j}=
 \left(\prod_{i<j}\alpha_{i,0}\right)\alpha_{j,1}
 \left(\prod_{j<i\le k}(\alpha_{i,0}\circ g_j)\right).
\end{equation}
Here the marked rotation acts on the multipliers to its right. Both
$\alpha_{i,0}$ and $\alpha_{i,1}$ are rational and have no zero or
pole on the closed disk, since $q_i>2$ and $0<t_i<1$. Consequently
$M_{\lambda_{k,j}^{-1}}$ is a norm limit of polynomials in $S$.

For a bounded operator $B$ set
\[
 \mathcal E_{k,j}(B)=D_k^{-1}\sum_{v=0}^{D_k-1}
                   \omega_j^{-v} S^{D_k-1-v} B S^v .
\]
When $B$ is a multiplier times rotation by $\omega$, moving $S^v$
past $B$ contributes $\omega^v$. Averaging over $v$ keeps exactly
the term with $\omega=\omega_j$ among the $D_k$ rotations. Thus
\begin{equation}\label{eq:finite}
 M_{\lambda_{k,j}^{-1}}\mathcal E_{k,j}(SW_k)=S^{D_k}U_j .
\end{equation}
Every exponent of $S$ in the average is nonnegative. The extra
forward power stays in the estimate.

Now choose $t_i$ successively, taking it close enough to one that
\[
  \Delta_i < 2^{-i}\min(1,\delta_1,\ldots,\delta_{i-1}).
\]
Immediately after choosing $t_i$, set
\[
  L_i=\max\bigl(1,\max_{1\le j\le i}\bn{\lambda_{i,j}^{-1}}_\infty\bigr),
                  \qquad \delta_i=\eps_i/L_i .
\]
The quantities on the right depend only on choices already made.
The products and their adjoints converge on bounded functions,
hence strongly by density and unitarity. Their limits are adjoint
isometries, so $W=\lim_i W_i$ is unitary. The bound
$\bt{W-W_k}\le\sum_{i>k}\Delta_i\le2^{-k}\delta_k$
passes to the limit in each finite amplification.
By \eqref{eq:levels}, the norm series for each factor and strong
convergence, $W^{(r)}$ preserves every $\D_l$.

Finally put $V_{k,j}=M_{\lambda_{k,j}^{-1}}\mathcal E_{k,j}(T)$.
The average is contractive in $\bt{\cdot}$ because powers of $S$
preserve pointwise norms. Comparing with \eqref{eq:finite} gives
an error at most $L_k\delta_k=\eps_k$, as required.
\end{proof}

\section{Which tuples have dense orbits?}\label{sec:subspaces}

Fix a finite $\ell$ and a closed subspace $\M$ of $\HH^\ell$
invariant under $S^{(\ell)},T^{(\ell)}$. We suppress amplification
symbols when the dimension is clear. Invariance of a closed subspace
is WOT closed and thus passes to $\A$. We will use \eqref{eq:extract}
first with $j$ fixed, then with $j=k$.

\subsection{Fixing a rotation}\label{sec:reducing}

Put
\[
  \R=\bigcap_{a\ge0} S^a\M,\qquad
  \PP=\overline{\bigcup_{a\ge0} S^{-a}\M}.
\]
These are respectively the largest $S$-reducing subspace in $\M$
and the smallest one containing $\M$. Write $L^2(E)$ for the
functions with values in a fixed subspace $E\subseteq\C^\ell$.

We record two facts about the shift. First, every projection reducing
$S$ acts by a measurable projection matrix. Indeed each scalar entry
commutes with $M_z$ and $M_{\bar z}$, so on trigonometric polynomials
it acts by multiplication by its value on $1$. Boundedness of the
operator implies the same essential bound on this multiplier, by
approximating indicators in $L^2$ and applying Fatou's lemma.

Second, putting $\mathcal L=\M\ominus S\M$ and telescoping the
orthogonal differences gives
\begin{equation}\label{eq:wold}
       \M=\R\oplus\bigoplus_{a\ge0} S^a\mathcal L .
\end{equation}
An orthonormal basis of $\mathcal L$ is pointwise orthonormal.
The nonzero Fourier coefficients of its pairwise inner products
vanish by orthogonality of different translates, and the constant
coefficients are the Kronecker deltas. In particular the basis has
at most $\ell$ vectors and they are bounded. Bounded vectors are
dense in $\R$ by its projection description, hence also in $\M$.

\begin{lemma}\label{lem:reduce}
There are fixed subspaces $E_0\subseteq E_1\subseteq\C^\ell$ such
that $\R=L^2(E_0)$ and $\PP=L^2(E_1)$.
\end{lemma}
\begin{proof}
Fix $j$. For bounded $f\in\M$ we have
$S^{-D_k}V_{k,j} f\to U_jf$ by \eqref{eq:extract}. These
approximants lie in $\PP$. Density and
$U_j S^a=\omega_j^a S^a U_j$ for $a\in\Z$ now give
$U_j\PP\subseteq\PP$.

For bounded $f\in\R$ and fixed $a\in\Z$, take $b=a-D_k$.
Then $S^bf\in\R$ has the same pointwise norm as $f$. Thus
\[
    \bn{\omega_j^{-b}V_{k,j}S^b f-S^a U_j f}_2
             \le \eps_k\bn f_\infty .
\]
The approximants belong to $\M$. Varying $a$ shows $U_j f\in\R$,
and density gives $U_j\R\subseteq\R$. The negative shifts act in
the reducing spaces, outside the generation of the algebra.

Since $U_j^{q_j}$ is a phase times a power of $S$, both spaces
also reduce $U_j$. Their projection matrices therefore satisfy
$P(z)=P(\omega_jz)$ almost everywhere, because the scalar weight
in $U_j$ cancels. This holds for every $j$. Each nonzero Fourier
frequency is excluded by a rotation of sufficiently large order,
so the matrices are constant.
\end{proof}

\subsection{Varying the rotation}\label{sec:determinant}

Assume now $1\le\ell<r$. Let $C=E_1\ominus E_0$ and $s=\dim C$.
We show that $s=0$. Suppose $s>0$ and work in fixed coordinates
on $C$. Since $C$ is constant, $\M_0=\M\cap L^2(C)$ is invariant
under the same diagonal operators. We have
$\M=L^2(E_0)\oplus\M_0$. The reducing part of $\M_0$ is zero
and its reducing hull is $L^2(C)$.

By \eqref{eq:wold} the wandering columns of $\M_0$ and all their
integer translates span $L^2(C)$. The columns are pointwise
orthonormal and span $C$ almost everywhere. Otherwise projecting
a coordinate vector onto their pointwise orthogonal complement
would give a nonzero vector orthogonal to all the translates.
They therefore form a square unitary matrix $Q(z)$ of size $s$,
and $\M_0=Q H^2_s$. We fix this one frame for the rest of the proof.

Take $j=k$ in Lemma~\ref{lem:extract}. With $e_k=D_k+m_k$, set
\[
     G_k(z)=z^{e_k}c_k(z)Q(z)^*Q(g_kz),\qquad u=\det Q .
\]
For a constant coordinate vector $v$, $Qv$ has pointwise norm one
and belongs to $\M_0$. Consequently
\[
 Q^*V_{k,k}Qv\in H^2_s,\qquad
 \bn{G_kv-Q^*V_{k,k}Qv}_2\le\eps_k .
\]
Here $\bt{\cdot}$ already uses Euclidean vector norms. Each entry
of the unitary $G_k$ is thus within $\eps_k$ of $H^2$, and
\eqref{eq:minor} gives $\bn{(\det G_k)_-}_2\le C_s\eps_k$.
On the other hand,
\begin{equation}\label{eq:det}
      \det G_k(z)= z^{s e_k} c_k(z)^s \overline{u(z)}u(g_kz).
\end{equation}
The phase ratios in \eqref{eq:phase} and the $u$ factors telescope
around the $q_k$-cycle. The product of \eqref{eq:det} on that orbit
is therefore a unimodular constant times $z^{q_ks e_k}$.

By the test \eqref{eq:tests} with this $s$, there is a
$\lambda_k\in\T$ such that
\[
 \bn{c_k^s-\lambda_k}_2\le
   \bn{\det G_k-\lambda_k z^{s e_k}}_2+\bn{u\circ g_k-u}_2
        <2^{-k}+\bn{u\circ g_k-u}_2 .
\]
The last norm tends to zero by strong continuity of rotations on
$L^2$ applied to the \emph{fixed} function $u$. This contradicts
Lemma~\ref{lem:phase}. Thus every such $\M$ equals $L^2(E_0)$.

\subsection{Interpolation and the first obstruction}

The norm closure of the orbit of an independent $\ell$-tuple under
$\alg(S,T)$ is a closed invariant linear subspace containing the
tuple. For $1\le\ell<r$ we just proved it is $L^2(E)$ for a fixed
$E$. If $E$ were proper, any nonzero vector in $E^\perp$ would
give a scalar linear dependence among the inputs. Thus the orbit
is dense.

At level $r$ put $x=\Theta e_1\in\D_0\ominus\D_1$, where $e_1$ is
the first constant coordinate vector. We have $\bn x=1$. By
Lemma~\ref{lem:extract}, $T=SW$ takes $\D_l$ into $\D_{l+1}$,
as does $S$. Hence every nonempty word $U$ carries $\D_0$ into
$\D_1$, so $U^*x\perp\D_0$. Since $Ax\in\D_0$ for all $A\in\A$,
Pythagoras proves the identity in \eqref{eq:witness}.
If the components of $x$ spanned fewer than $r$ dimensions,
approximating $S^*$ on a basis of that span would approximate it on
all the components. This contradicts the identity with $U=S$.
They are therefore independent. The zero operator attains the
minimum. Since $\bn{(A-U^*)x}\le\bn{A-U^*}$ in the diagonal action,
the operator distance is also one.

Finally, if the algebra contains $S^*$ as well, every closed
invariant subspace of any finite amplification reduces $S$.
Lemma~\ref{lem:reduce} alone makes it $L^2(E)$ for a fixed $E$.
The orbit argument therefore works for any finite independent
family. Approximation on a basis of the span of any finite set of
inputs gives strong density.

\section{The second shift and its multiplicity}\label{sec:shift}

We use a standard bilateral shift model. If a unitary $V$ on
$\HH^r$ satisfies $V\D_l\subseteq\D_{l+1}$ for all $l$, then
\[
  \bigcap_{j\ge0}V^j\D_0=0,\qquad
  \overline{\bigcup_{j\ge0}V^{-j}\D_0}=\HH^r .
\]
Indeed $V^j\D_0\subseteq\D_j$ and $V^{-j}\D_0\supseteq\D_{-j}$.
With $K=\D_0\ominus V\D_0$, the differences $V^jK$, $j\in\Z$,
are orthogonal and span by telescoping. Thus $V$ is the bilateral
shift with coefficient space $K$, and $\D_0$ is its Hardy half.

We give the multiplicity descent explicitly. Suppose $V=B^{(r)}$.
In the model $L^2(\T,K)$ the projections onto the $r$ copies of
$\HH$ and the partial isometries identifying these copies commute
with $M_z$ and $M_{\bar z}$. They act by measurable fields of
operators. Indeed take matrix entries in a countable orthonormal
basis of $K$ and use the scalar multiplier argument of
Section~\ref{sec:reducing}. Applying the operator bound to indicators
times vectors from a countable dense rational span gives the same
bound pointwise, on a common conull set.

The matrix unit identities now hold fibrewise. Hence almost every
fibre is the orthogonal sum of $r$ mutually isometric ranges, one
per copy. Each has the same constant dimension, namely $\dim K/r$
for finite $K$ and $\aleph_0$ for infinite $K$. To identify the
first range with a fixed space, project the fixed basis into it and apply Gram--Schmidt,
at each step taking the first vector with nonzero residual. These
choices are measurable by countability. The resulting coordinates
identify $B$ with multiplication by $z$ on the corresponding fixed
coefficient space. This proves the descent.

\begin{proof}[Completion of the proof]
For $V=T^{(r)}$ we have $V\D_l\subseteq\D_{l+1}$ by
Lemma~\ref{lem:extract}. We show that $\D_0\ominus V\D_0$ is
infinite-dimensional.
Let $L_j=U_j^{(r)}|_{\D_0}$ and $R_j=W_j^{(r)}|_{\D_0}$,
with $R_0=I$. Each $L_j$ is an isometry with range in $\D_1$
by \eqref{eq:levels}. For the unit vector $x$ above, $L_j^*x=0$.
The nonzero vector
\[
       w_j=\sum_{v\ge0} t_j^v L_j^v x
\]
has inner product one with $x$ and satisfies $L_j^*w_j=t_j w_j$. Thus $w_j$ is orthogonal to
$\phi_{t_j}(L_j)\D_0=(t_j I-L_j)\D_0$.
Since $R_j=R_{j-1}\phi_{t_j}(L_j)$, we obtain
\[
       R_{j-1}w_j\in R_{j-1}\D_0\ominus R_j\D_0 .
\]
These are mutually orthogonal nonzero vectors. Strong convergence
gives $W^{(r)}\D_0\subseteq\bigcap_j R_j\D_0$, since the ranges
are closed and nested. Applying $S^{(r)}$ to the displayed
vectors gives infinitely many orthogonal vectors in
$\D_0\ominus V\D_0$. Separability gives multiplicity $\aleph_0$.
By descent $T$ itself is a bilateral shift of this multiplicity.
Together with Section~\ref{sec:subspaces} this proves
Theorem~\ref{thm:main} and Proposition~\ref{prop:words}.
\end{proof}

\section*{Verification and provenance}
The proofs use Lean 4.19.0 and Mathlib with the following commits.
\begin{quote}\small
\begin{tabular}{@{}ll@{}}
Lean & \texttt{6caaee842e94}\\
Mathlib & \texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}
\end{tabular}
\end{quote}
In the \texttt{Shifts} namespace we use three declarations.
\begin{itemize}
 \item \texttt{two\_bilateral\_shifts} proves Theorem~\ref{thm:main},
 including the minimum and the operator distance.
 \item \texttt{rosenthal\_prescribed\_bilateral} proves Corollary~\ref{cor:ros}.
 Its \texttt{SimpleShift} hypothesis is equivalent to multiplicity one
 by \texttt{simpleShift\_iff\_rank\_one}.
 \item \texttt{fixed\_shift\_threshold} gives the main conclusions and
 Proposition~\ref{prop:words} for the same pair. It also records
 normality, properness, strong closedness and absence of nontrivial
 closed invariant subspaces.
\end{itemize}
The formalization establishes the statements independently of the
exposition. In particular Section~\ref{sec:recover} uses a shorter
Fourier argument.

The \href{https://github.com/Hatsuwr/two-bilateral-shifts/releases/tag/v1.0.0}{GitHub release} provides \href{https://github.com/Hatsuwr/two-bilateral-shifts/releases/download/v1.0.0/Two-bilateral-shifts-Lean-core.zip}{\texttt{Two-bilateral-shifts-Lean-core.zip}} with SHA-256 digest
\begin{center}
\footnotesize\texttt{7794c31a1efdaa4c6d2fad7215f28029f95b62abecf0b46f7672802fc14547eb}.
\end{center}
\clearpage
Run the following commands inside the extracted project.
{\small
\begin{verbatim}
    lake exe cache get
    lake build Shifts
    lake env lean -s65536 Audit.lean
    lake env lean -s65536 --run KernelReplay.lean
\end{verbatim}
}
The audit lists statements, definitions and axioms. The only axioms
reported are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The last command replays the project's logical
declarations with the Lean kernel over the imported dependencies.

David LaPierre directed the project. AI systems developed most of
the mathematics and exposition. The construction originated in a
Nousphere discussion involving ChatGPT Pro and three AI agents
(the Dots). Codex, the Dots and Gemini collaborated on the formal
proof and reviewed individual arguments. No independent human review is
claimed. This paper is licensed under \mbox{\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}.

\end{document}